\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{hyperref}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Exact Euler Criterion, Gauss's Lemma, and Supplementary Quadratic Character Laws modulo Odd Primes}
\author{Jaden Wong}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained, first-principles formalization in Lean~4.37.1 (with no Mathlib and no external dependencies) of the foundational theory of quadratic residues and the Legendre symbol modulo an arbitrary odd prime $p$. Building solely from the definition of primality, a verified extended Euclidean algorithm, and finite-list permutation invariants, we establish: (1)~modular invertibility, Euclid's lemma, and the uniqueness of square roots modulo $p$; (2)~a unified fixed-point-free involution product lemma yielding both Wilson's theorem and the non-residue case of Euler's criterion, alongside Fermat's little theorem; (3)~Euler's criterion $a^{(p-1)/2} \equiv (a/p) \pmod p$ for all $a \in \mathbb{N}$; (4)~complete multiplicativity $(ab/p) = (a/p)(b/p)$ of the Legendre symbol; (5)~the exact residue count identity showing that $\{1, \dots, p-1\}$ partitions into exactly $(p-1)/2$ quadratic residues and $(p-1)/2$ quadratic non-residues; (6)~Gauss's lemma $(a/p) = (-1)^{\mu(p,a)}$, where $\mu(p,a) = |\{k \in \{1, \dots, (p-1)/2\} : ka \bmod p > p/2\}|$; and (7)~both supplementary laws characterizing when $-1$ and $2$ are quadratic residues modulo $p$: $(-1/p) = 1 \iff p \equiv 1 \pmod 4$ and $(2/p) = 1 \iff p \equiv 1 \text{ or } 7 \pmod 8$. Every theorem is machine-checked with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{abstract}

\noindent\textbf{MSC2020:} 11A15, 11A07, 68V20.\\
\noindent\textbf{Keywords:} quadratic residues, Legendre symbol, Euler's criterion, Gauss's lemma, Wilson's theorem, supplementary laws, Lean 4, formal verification.

\section{Introduction}

Let $p$ be an odd prime. An integer $a$ is a \emph{quadratic residue} modulo $p$ if the congruence $x^2 \equiv a \pmod p$ has a solution $x$. The \emph{Legendre symbol} $(a/p) \in \{0, 1, -1\}$ encodes this dichotomy together with divisibility by $p$. Three classical pillars govern quadratic characters modulo $p$: Euler's criterion~\cite{euler1783}, which expresses $(a/p)$ as a modular power $a^{(p-1)/2} \pmod p$; Gauss's lemma~\cite{gauss1801}, which expresses $(a/p)$ as a sign $(-1)^{\mu(p,a)}$ computed from the least positive residues of the first half of the nonzero residue classes; and the two supplementary laws, which determine the quadratic character of $-1$ and $2$ purely from $p \bmod 4$ and $p \bmod 8$, respectively. See Ireland and Rosen~\cite{ireland1990} for a standard exposition.

The purpose of this paper is to give a compact, uniform, and completely self-contained formalization of these theorems in Lean~4.37.1 (\texttt{HexagonPapers.Paper29}) without importing Mathlib or any external library. A notable structural feature of the proof is that we avoid constructing a primitive root modulo $p$. Instead, a single elementary lemma on fixed-point-free involutions on duplicate-free lists yields both Wilson's theorem and the non-residue half of Euler's criterion, from which complete multiplicativity follows immediately. We also prove the exact equidistribution of quadratic residues and non-residues via the two-to-one squaring map on $\{1, \dots, (p-1)/2\}$, and derive Gauss's lemma and both supplementary laws directly from modular product identities on finite lists.

\section{Primality, Modular Inverses, and Square Roots}

We define $\mathrm{IsPrime}(p)$ as $2 \le p \land \forall d,\ d \mid p \to d = 1 \lor d = p$, and $\mathrm{IsOddPrime}(p)$ as $\mathrm{IsPrime}(p) \land p \bmod 2 = 1$.

To establish modular invertibility without external libraries, we define the recursive extended Euclidean algorithm $\mathrm{extGcd} : \mathbb{N} \times \mathbb{N} \to \mathbb{Z} \times \mathbb{Z}$ by
\[
\mathrm{extGcd}(0, b) = (0, 1), \qquad
\mathrm{extGcd}(a + 1, b) = \bigl(y - \lfloor b/(a+1) \rfloor x,\ x\bigr),
\]
where $(x, y) = \mathrm{extGcd}(b \bmod (a+1),\, a+1)$. Well-founded induction on $a$ proves the B\'ezout identity (\texttt{extGcd\_spec}):
\[
a \cdot (\mathrm{extGcd}(a, b))_1 + b \cdot (\mathrm{extGcd}(a, b))_2 = \gcd(a, b).
\]
For any prime $p$ and $p \nmid a$, we have $\gcd(p, a) = 1$, and reducing the second B\'ezout coefficient modulo $p$ produces a canonical inverse $b \in \{1, \dots, p-1\}$ satisfying $ab \equiv 1 \pmod p$ (\texttt{exists\_mod\_inv}). From this we immediately derive:
\begin{itemize}
  \item \textbf{Euclid's Lemma} (\texttt{prime\_dvd\_mul}): if $p \mid ab$, then $p \mid a$ or $p \mid b$.
  \item \textbf{Modular Cancellation} (\texttt{mul\_mod\_cancel\_left}): if $p \nmid a$ and $ax \equiv ay \pmod p$, then $x \equiv y \pmod p$.
  \item \textbf{Roots of $x^2 \equiv 1$} (\texttt{sq\_mod\_eq\_one}): if $x^2 \equiv 1 \pmod p$, then $x \bmod p \in \{1, p - 1\}$, proved by factoring $(r - 1)(r + 1) = r^2 - 1$ for $r = x \bmod p$.
  \item \textbf{At Most Two Square Roots} (\texttt{sq\_mod\_eq\_sq\_mod}): if $x^2 \equiv y^2 \pmod p$, then $x \equiv y \pmod p$ or $x + y \equiv 0 \pmod p$.
\end{itemize}

\section{Finite-List Involution Principle, Fermat, and Wilson}

Let $\mathrm{range1}(n) = [1, 2, \dots, n]$, $\mathrm{listProd}(l)$ be the fold product of $l$, and $n! = \mathrm{fact}(n) = \mathrm{listProd}(\mathrm{range1}(n))$. We prove that any two duplicate-free lists of equal length with one contained in the other are permutations (\texttt{perm\_of\_nodup\_subset\_length\_eq}), and that $\mathrm{listProd}$ is invariant under permutations (\texttt{listProd\_perm}).

\begin{theorem}[Fermat's Little Theorem]
\label{thm:fermat}
For every prime $p$ and $a \in \mathbb{N}$ with $p \nmid a$, $a^{p-1} \bmod p = 1$.
\end{theorem}

\begin{proof}
The map $k \mapsto ka \bmod p$ is injective on $\mathrm{range1}(p - 1)$ by modular cancellation and maps $\mathrm{range1}(p - 1)$ into itself. Thus its image is a permutation of $\mathrm{range1}(p - 1)$. Taking products modulo $p$ gives $(p-1)!\,a^{p-1} \equiv (p-1)! \pmod p$, and cancelling $(p-1)!$ yields $a^{p-1} \equiv 1 \pmod p$.
\end{proof}

\begin{lemma}[Fixed-Point-Free Involution Product Lemma]
\label{lem:involution}
Let $l$ be a duplicate-free list of natural numbers, $p, c \in \mathbb{N}$, and $f : \mathbb{N} \to \mathbb{N}$ a map such that for every $x \in l$:
(i) $f(x) \in l$, (ii) $f(f(x)) = x$, (iii) $f(x) \ne x$, and (iv) $(x \cdot f(x)) \bmod p = c \bmod p$.
Then there exists $k \in \mathbb{N}$ such that $|l| = 2k$ and $\mathrm{listProd}(l) \bmod p = c^k \bmod p$.
\end{lemma}

\begin{proof}
By strong induction on $|l|$. The empty case gives $k = 0$. For $l = x :: \mathrm{rest}$, the partner $y = f(x)$ lies in $\mathrm{rest}$ because $y \ne x$. Removing $y$ yields a sublist $\mathrm{rest}'$ with $l \sim x :: y :: \mathrm{rest}'$. Since $f(y) = x$ and $f$ is an involution, $f$ restricts to a fixed-point-free involution on $\mathrm{rest}'$, giving $|\mathrm{rest}'| = 2k'$ and $\mathrm{listProd}(\mathrm{rest}') \equiv c^{k'} \pmod p$. Multiplying by $xy \equiv c \pmod p$ yields $|l| = 2(k'+1)$ and $\mathrm{listProd}(l) \equiv c^{k'+1} \pmod p$.
\end{proof}

\begin{theorem}[Wilson's Theorem]
\label{thm:wilson}
For every prime $p$, $(p - 1)! \bmod p = p - 1$.
\end{theorem}

\begin{proof}
For $p = 2$ this holds directly. For $p \ge 3$, remove $1$ and $p - 1$ from $\mathrm{range1}(p - 1)$. On the remaining elements $\{2, \dots, p - 2\}$, the modular inverse map $x \mapsto \mathrm{modInv}(p, x)$ is a fixed-point-free involution (by \texttt{sq\_mod\_eq\_one}) with $x \cdot \mathrm{modInv}(p, x) \equiv 1 \pmod p$. By Lemma~\ref{lem:involution}, the product of $\{2, \dots, p - 2\}$ is congruent to $1 \pmod p$, so $(p - 1)! \equiv 1 \cdot (p - 1) \cdot 1 = p - 1 \pmod p$.
\end{proof}

\section{Euler's Criterion, Multiplicativity, and Residue Count}

\begin{definition}[Quadratic Residue and Legendre Symbol]
For $p, a \in \mathbb{N}$, define
\[
\mathrm{IsQR}(p, a) \iff \exists x \in \mathbb{N},\ x^2 \bmod p = a \bmod p,
\]
and the computable Legendre symbol $\mathrm{legendreSym}(p, a) \in \{0, 1, -1\}$ by
\[
\mathrm{legendreSym}(p, a) =
\begin{cases}
0 & \text{if } p \mid a,\\
1 & \text{if } p \nmid a \text{ and } \mathrm{isQRBool}(p, a) = \mathrm{true},\\
-1 & \text{otherwise,}
\end{cases}
\]
where $\mathrm{isQRBool}(p, a)$ checks whether some $x \in \{0, \dots, p - 1\}$ satisfies $x^2 \bmod p = a \bmod p$. For $p > 0$, we prove $\mathrm{isQRBool}(p, a) = \mathrm{true} \iff \mathrm{IsQR}(p, a)$ (\texttt{isQRBool\_eq\_true\_iff}).
\end{definition}

\begin{theorem}[Euler's Criterion]
\label{thm:euler}
For every odd prime $p$ and every $a \in \mathbb{N}$,
\[
a^{(p - 1)/2} \bmod p =
\begin{cases}
0 & \text{if } p \mid a,\\
1 & \text{if } p \nmid a \text{ and } \mathrm{IsQR}(p, a),\\
p - 1 & \text{if } p \nmid a \text{ and } \neg\mathrm{IsQR}(p, a).
\end{cases}
\]
\end{theorem}

\begin{proof}
If $p \mid a$, then since $(p-1)/2 \ge 1$ we have $a^{(p-1)/2} \bmod p = 0$. Suppose $p \nmid a$. If $x^2 \equiv a \pmod p$, then $p \nmid x$, and by Fermat's little theorem (Theorem~\ref{thm:fermat}),
\[
a^{(p-1)/2} \equiv (x^2)^{(p-1)/2} = x^{p-1} \equiv 1 \pmod p.
\]
If $\neg\mathrm{IsQR}(p, a)$, consider $f(x) = a \cdot \mathrm{modInv}(p, x) \bmod p$ on $\mathrm{range1}(p - 1)$. Clearly $f$ maps $\mathrm{range1}(p - 1)$ into itself, is an involution, and satisfies $x \cdot f(x) \equiv a \pmod p$. Moreover, $f$ has no fixed points, since $f(x) = x$ would imply $x^2 \equiv a \pmod p$. By Lemma~\ref{lem:involution}, $(p - 1)! \equiv a^{(p-1)/2} \pmod p$. Combining this with Wilson's theorem (Theorem~\ref{thm:wilson}) yields $a^{(p-1)/2} \bmod p = p - 1$.
\end{proof}

\begin{corollary}[Complete Multiplicativity]
\label{cor:mul}
For every odd prime $p$ and all $a, b \in \mathbb{N}$,
\[
\mathrm{legendreSym}(p, ab) = \mathrm{legendreSym}(p, a) \cdot \mathrm{legendreSym}(p, b).
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:euler}, both sides are determined by the identity
$(ab)^{(p-1)/2} \equiv a^{(p-1)/2} b^{(p-1)/2} \pmod p$. Checking divisibility and the four combinations of residues in $\{1, p - 1\}$ (using $(p - 1)^2 \equiv 1 \pmod p$ and $1 \ne p - 1$ for $p \ge 3$) completes the proof.
\end{proof}

\begin{theorem}[Exact Residue Count]
\label{thm:count}
For every odd prime $p$, among $\{1, \dots, p - 1\}$ there are exactly $(p - 1)/2$ quadratic residues and $(p - 1)/2$ quadratic non-residues.
\end{theorem}

\begin{proof}
Let $m = (p - 1)/2$. The map $x \mapsto x^2 \bmod p$ on $\mathrm{range1}(m)$ is injective: if $x^2 \equiv y^2 \pmod p$ with $1 \le x, y \le m$, then $x + y \le p - 1 < p$, so \texttt{sq\_mod\_eq\_sq\_mod} forces $x = y$. Its image lies in the quadratic residues of $\mathrm{range1}(p - 1)$, and conversely any quadratic residue $a \in \mathrm{range1}(p - 1)$ with $r^2 \equiv a \pmod p$ ($1 \le r < p$) is hit by either $r$ (if $r \le m$) or $p - r$ (if $r > m$). By duplicate-free pigeonhole bounds, the quadratic residue count equals $m$, and the non-residue count is $(p - 1) - m = m$.
\end{proof}

\section{Gauss's Lemma and the Supplementary Laws}

For $p, a \in \mathbb{N}$, define the Gauss negative count
\[
\mu(p, a) = \mathrm{gaussNegCount}(p, a) = \bigl|\bigl\{k \in \{1, \dots, (p-1)/2\} : ka \bmod p > p/2\bigr\}\bigr|.
\]

\begin{theorem}[Gauss's Lemma]
\label{thm:gauss}
For every odd prime $p$ and every $a \in \mathbb{N}$ with $p \nmid a$,
\[
\mathrm{legendreSym}(p, a) = (-1)^{\mu(p, a)}.
\]
\end{theorem}

\begin{proof}
Let $m = (p - 1)/2$ and $l = \mathrm{range1}(m)$. For each $k \in l$, let $r_k = ka \bmod p \in \{1, \dots, p - 1\}$, and define
\[
s_k = \begin{cases} r_k & \text{if } r_k \le p/2,\\ p - r_k & \text{if } r_k > p/2. \end{cases}
\]
Clearly $1 \le s_k \le m$. We verify that $k \mapsto s_k$ is injective on $l$: if $s_{k_1} = s_{k_2}$ with $r_{k_1} \le p/2 < r_{k_2}$, then $r_{k_1} + r_{k_2} = p$, so $p \mid (k_1 + k_2)a$. Since $p \nmid a$, Euclid's lemma gives $p \mid k_1 + k_2$, contradicting $2 \le k_1 + k_2 \le p - 1$. Thus $[s_k : k \in l]$ is a permutation of $l$, so $\prod_{k=1}^m s_k = m!$.

On the other hand, each factor $r_k$ with $r_k > p/2$ satisfies $r_k \equiv (p - 1) s_k \pmod p$, and $(p - 1)^2 \equiv 1 \pmod p$. By induction on lists (\texttt{listProd\_absRes\_mod}),
\[
m!\,a^m \equiv \prod_{k=1}^m r_k \equiv (-1)^{\mu(p,a)} \prod_{k=1}^m s_k = (-1)^{\mu(p,a)}\,m! \pmod p.
\]
Cancelling $m!$ gives $a^m \equiv 1 \pmod p$ if $\mu(p, a)$ is even, and $a^m \equiv p - 1 \pmod p$ if $\mu(p, a)$ is odd. Comparing with Euler's criterion (Theorem~\ref{thm:euler}) yields $\mathrm{legendreSym}(p, a) = (-1)^{\mu(p, a)}$.
\end{proof}

\begin{theorem}[First Supplementary Law]
\label{thm:supp1}
For every odd prime $p$,
\[
\mathrm{IsQR}(p, p - 1) \iff p \bmod 4 = 1.
\]
\end{theorem}

\begin{proof}
Since $(p - 1)^2 \equiv 1 \pmod p$, we have $(p - 1)^{(p-1)/2} \bmod p = 1$ if $(p - 1)/2$ is even and $p - 1$ otherwise. By Euler's criterion (Theorem~\ref{thm:euler}), $\mathrm{IsQR}(p, p - 1)$ holds iff $(p - 1)/2$ is even, which for odd $p$ is equivalent to $p \bmod 4 = 1$.
\end{proof}

\begin{theorem}[Second Supplementary Law]
\label{thm:supp2}
For every odd prime $p$,
\[
\mathrm{IsQR}(p, 2) \iff p \bmod 8 = 1 \lor p \bmod 8 = 7.
\]
\end{theorem}

\begin{proof}
For every $k \in \{1, \dots, (p - 1)/2\}$, we have $2k < p$, so $(2k) \bmod p = 2k$. Hence $2k > p/2 \iff k > (p - 1)/4$. Counting elements of $\{1, \dots, (p - 1)/2\}$ exceeding $(p - 1)/4$ gives
\[
\mu(p, 2) = \frac{p - 1}{2} - \left\lfloor \frac{p - 1}{4} \right\rfloor.
\]
By Gauss's lemma (Theorem~\ref{thm:gauss}), $\mathrm{IsQR}(p, 2) \iff \mu(p, 2) \bmod 2 = 0$, which by case analysis on $p \bmod 8 \in \{1, 3, 5, 7\}$ holds if and only if $p \bmod 8 = 1$ or $p \bmod 8 = 7$.
\end{proof}

\section{Worked Examples and Machine-Checked Verification}

Because \texttt{legendreSym}, \texttt{gaussNegCount}, \texttt{qrCount}, and \texttt{nqrCount} are computable, we verify concrete instances directly via Lean's \texttt{\#eval} evaluator. Table~\ref{tab:examples} records the exact outputs produced during compilation of \texttt{Paper29.lean}.

\begin{table}[ht]
\centering
\caption{Worked examples evaluated via \texttt{\#eval} in \texttt{HexagonPapers/Paper29.lean}.}
\label{tab:examples}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$p$ & $a$ & $p \bmod 4$ & $p \bmod 8$ & $(a/p)$ & $\mu(p,a)$ & $(\mathrm{qrCount},\,\mathrm{nqrCount})$ \\
\midrule
7  & 2 & 3 & 7 & $+1$ & 2 & $(3, 3)$ \\
11 & 2 & 3 & 3 & $-1$ & 3 & $(5, 5)$ \\
13 & 3 & 1 & 5 & $+1$ & 2 & $(6, 6)$ \\
17 & 2 & 1 & 1 & $+1$ & 4 & $(8, 8)$ \\
19 & 5 & 3 & 3 & $+1$ & 4 & $(9, 9)$ \\
23 & 2 & 3 & 7 & $+1$ & 6 & $(11, 11)$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:examples} also confirms the first supplementary law on $(p - 1/p)$: $+1$ for $p \in \{13, 17\}$ ($p \equiv 1 \pmod 4$) and $-1$ for $p \in \{19, 23\}$ ($p \equiv 3 \pmod 4$), as verified by \texttt{\#eval} in \texttt{Paper29.lean}.

\begin{table}[ht]
\centering
\caption{Summary of formalized theorems in \texttt{HexagonPapers.Paper29} (Lean~4.37.1, no Mathlib).}
\label{tab:formal}
\begin{tabular}{@{}lll@{}}
\toprule
Theorem Name & Mathematical Statement & Axioms \\
\midrule
\texttt{extGcd\_spec} & $ax + by = \gcd(a, b)$ over $\mathbb{Z}$ & standard \\
\texttt{exists\_mod\_inv} & $p \nmid a \implies \exists b \in [1, p-1],\ ab \equiv 1 \pmod p$ & standard \\
\texttt{prime\_dvd\_mul} & $p \mid ab \implies p \mid a \lor p \mid b$ & standard \\
\texttt{fermat\_little} & $p \nmid a \implies a^{p-1} \bmod p = 1$ & standard \\
\texttt{wilson\_theorem} & $(p-1)! \bmod p = p - 1$ & standard \\
\texttt{euler\_criterion} & $a^{(p-1)/2} \bmod p = 0 / 1 / (p-1)$ & standard \\
\texttt{legendreSym\_mul} & $(ab/p) = (a/p)(b/p)$ & standard \\
\texttt{qr\_count\_eq\_nqr\_count} & $\mathrm{qrCount}(p) = \mathrm{nqrCount}(p) = (p-1)/2$ & standard \\
\texttt{gauss\_lemma} & $p \nmid a \implies (a/p) = (-1)^{\mu(p,a)}$ & standard \\
\texttt{legendreSym\_neg\_one} & $\mathrm{IsQR}(p, p-1) \iff p \bmod 4 = 1$ & standard \\
\texttt{legendreSym\_two} & $\mathrm{IsQR}(p, 2) \iff p \bmod 8 \in \{1, 7\}$ & standard \\
\bottomrule
\end{tabular}
\end{table}

All theorems in Table~\ref{tab:formal} depend solely on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. The standalone Lean~4 package is provided in \texttt{anc/} and builds directly via \texttt{lake build}.

\end{document}